\documentclass[11pt,a4paper,twoside]{article}
\usepackage[T1]{fontenc}
\usepackage[english]{babel}
\usepackage[hmargin=28mm,top=27mm,bottom=26mm,headheight=15pt,headsep=7mm]{geometry}
\usepackage{amsmath,amsthm,mathtools}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype,booktabs,array,xcolor,fancyhdr}
\usepackage{titlesec}
\usepackage{hyperref}
\usepackage{bookmark}
\definecolor{link}{HTML}{144965}
\hypersetup{
  colorlinks=true,linkcolor=link,citecolor=link,urlcolor=link,
  pdftitle={Non-unimodal dominant lower Bruhat intervals},
  pdfauthor={Henry Shing and Xun Xie},
  pdfsubject={Rank sequences of spherical Schubert varieties in affine Grassmannians},
  pdfkeywords={affine Weyl group, Bruhat order, unimodality, affine Grassmannian, Gaussian binomial coefficient},
  pdfdisplaydoctitle=true,pdfstartview=FitH}
\fancypagestyle{opening}{\fancyhf{}\fancyfoot[C]{\small\thepage}
  }
\titleformat{\section}{\large\bfseries}{\thesection.}{.55em}{}
\titlespacing*{\section}{0pt}{12pt plus 2pt minus 1pt}{6pt}
\titleformat{\subsection}[runin]{\bfseries}{\thesubsection.}{.5em}{}[.]
\titlespacing*{\subsection}{0pt}{8pt plus 2pt minus 1pt}{.55em}
\newtheorem{thm}{Theorem}

\newtheorem{lem}{Lemma}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb Z_{\ge0}}
\newcommand{\Q}{\mathbb Q}
\newcommand{\W}{\prescript{f}{}{W}}
\newcommand{\htg}{\operatorname{ht}}
\newcommand{\gauss}[2]{\genfrac{[}{]}{0pt}{}{#1}{#2}_{\!q}}
\newcommand{\coeff}[1]{[q^{#1}]}
\newcommand{\wt}{\widetilde}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\A}{\mathrm A}
\newcommand{\B}{\mathrm B}
\newcommand{\C}{\mathrm C}
\newcommand{\D}{\mathrm D}
\DeclareMathOperator{\conv}{conv}
\DeclareMathOperator{\Stab}{Stab}
\title{Non-unimodal dominant lower Bruhat intervals}
\author{Henry Shing \and Xun Xie}
\date{December 18, 2026}
\begin{document}
\thispagestyle{opening}
\begin{center}
  {\LARGE\bfseries Non-unimodal dominant lower Bruhat intervals\par}
  \vspace{11pt}
  {\large Henry Shing \enspace and \enspace Xun Xie\par}
  \vspace{4pt}
  Beijing Institute of Technology\par
  \vspace{3pt}
  {\small December 18, 2026\par}
\end{center}

\begin{abstract}
We disprove the conjecture of Burrull, Gui and Hu that dominant lower
Bruhat intervals in affine Weyl groups have unimodal rank sequences.
In type $\widetilde A_4$ the translation by $m(1,1,0,0,-2)$ gives a
strict local minimum at rank $10m-1$ for every integer $m\ge3$.
For a two-parameter family in the same type, we determine when the
maximum shifts from rank $10m-2$ to rank $10m$. At the transition
these are the only two maximizing ranks. As the translation vectors
recede from every wall of the dominant chamber, the gap between this
common maximum and the intervening rank grows without bound.
We also give infinite families in types $\widetilde B_n$,
$\widetilde C_n$ and $\widetilde D_n$.
The proofs track how dominance inequalities alter consecutive coefficients
of Gaussian binomials.
\end{abstract}

\section{Introduction}\label{sec:intro}
Let $\Phi$ be an irreducible crystallographic root system, $W_f$ its finite
Weyl group and $Q^\vee$ its coroot lattice. Write $W=Q^\vee\rtimes W_f$
for the affine Weyl group, with length function $\ell$ and Bruhat order
$\le$. Let $\W$ be the set of shortest representatives of the cosets
$W_f w$. For a dominant $\lambda\in Q^\vee$, translation by $\lambda$
defines an element $t_\lambda\in\W$. The \emph{dominant lower Bruhat
interval} and its rank numbers are
\[
 I_\lambda=\{w\in\W:w\le t_\lambda\},\qquad
 b_i(\lambda)=\#\{w\in I_\lambda:\ell(w)=i\}
 \quad (0\le i\le d=\ell(t_\lambda)).
\]
We write $b_i$ when $\lambda$ is clear and put $P_\lambda(q)=\sum_i b_iq^i$.

In the conventions of \cite[\S1.2.1]{BGH}, the spherical Schubert variety
$X_\lambda$ in the affine Grassmannian has an affine paving indexed by
$w^{-1}$ for $w\in I_\lambda$. The corresponding cell has complex dimension
$\ell(w)$. Thus $b_i=\dim_{\Q}H^{2i}(X_\lambda;\Q)$ for ordinary cohomology.
By Bj\"orner and Ekedahl \cite[Theorem~A]{BE},
\[
 b_i\le b_j\qquad\text{whenever }0\le i<j\le d-i.
\]
In particular, the ranks grow weakly through the first half of the interval.
Burrull, Gui and Hu \cite[Conjecture~1.8]{BGH} conjectured that the full
sequence is unimodal, meaning that it first weakly increases and then
weakly decreases.

For $\Phi=\A_4$ and $\lambda=(3,3,0,0,-6)$, the length is $42$ and
\[
                  (b_{28},b_{29},b_{30})=(147,146,147).
\]
Both occurrences of $147$ are global maxima. We show that the drop
and recovery persist along the ray $m(1,1,0,0,-2)$ for every $m\ge3$.
By varying the direction we also obtain pairs of equal maxima with an
unbounded gap between their common value and the intervening rank.

The source of the drop is visible in a single Gaussian binomial.
Before imposing the dominance inequalities, the three counts in this
example are $147,147,150$. The inequalities remove $0,1,3$
contributions, respectively. The equality of the first two counts makes the removal
of just one term decisive. Sections~\ref{sec:central}--\ref{sec:move}
show how this calculation extends to two parameters.
For a short verification of non-unimodality alone,
Section~\ref{sec:count} gives a five-row calculation in type $\C_6$.

\vfill
\noindent{\footnotesize\emph{2020 Mathematics Subject Classification.}
Primary 20F55, 05E16. Secondary 05A17, 14M15.\par}
\noindent{\footnotesize\emph{Keywords.} Affine Weyl group, Bruhat order,
unimodality, affine Grassmannian, Gaussian binomial.\par}

\newpage
\section{Main results}\label{sec:main}
Type labels below refer to the finite root system $\Phi$. We use
$\N=\{0,1,2,\ldots\}$ and set
\[
 h(u)=\#\{(a,b)\in\N^2:2a+3b=u\}.
\]
For $u\ge0$, the possible values of $b$ have the parity of $u$ and
satisfy $0\le b\le\lfloor u/3\rfloor$. In particular,
\begin{equation}\label{eq:h}
 h(u)=\floor{u/6}+1-\mathbf1_{\{u\equiv1\bmod 6\}}\quad(u\ge0),
 \qquad h(u)=0\quad(u<0).
\end{equation}

\begin{thm}\label{thm:A}
In type $\A_4$ write $Q^\vee=\{x\in\Z^5:\sum_i x_i=0\}$.
For $t\in\N$ set
\[
 T=\binom{t+1}{2},\qquad M=12T+3,\qquad
 \delta_t=1+5T-\ceil{t/2}.
\]
For every integer $m\ge 3(t+1)$, take
$\lambda=(m,m-t,t,0,-2m)$ and $k=10m-1$. Then
\[
 b_{k-1}-b_k=\delta_t,\qquad
 b_{k+1}-b_k=\delta_t+h(5m)-h(5M).
\]
For $m\ge 6T+3$, the set of ranks attaining the global maximum is
\[
 \{k-1\}\quad(m<M),\qquad
 \{k-1,k+1\}\quad(m=M),\qquad
 \{k+1\}\quad(m>M).
\]
For $m\ge M$, rank $k$ is a strict local minimum and both neighbors
are strict local maxima.
\end{thm}

For $t=0$ the theorem gives the entire ray $m(1,1,0,0,-2)$ for $m\ge3$.
The two differences are $1$ and $h(5m)-2$. After the normalization
of \cite[Theorem~1.3 and Corollary~1.6]{BGH}, which divides lengths
by $m$ and counts by $m^3$, both differences tend to zero. This explains
how non-unimodality at each scale is compatible with a log-concave limit.

For $m=M$ the simple-root pairings are $t,M-2t,t,2M$. Their minimum
tends to infinity with $t$, as does $\delta_t$. Thus the two equal peaks
occur for regular translations arbitrarily far from every chamber wall.
For instance, $t=1$ gives $\lambda=(15,14,1,0,-30)$ and
$(b_{148},b_{149},b_{150})=(12\,909,12\,904,12\,909)$. With $t=1$ fixed,
$b_{k+1}-b_{k-1}$ takes the values $-1,0,1$ as $m$ runs through $14,15,16$.

\begin{thm}\label{thm:BCD}
In the standard coordinates take $\lambda=(2,2,0^{n-2})$, where $0^r$
denotes $r$ zeros. Set $a=0,1,2$ in types $\C_n,\B_n,\D_n$, respectively.
If $n\ge6+2a$ and $k=4n-2a+2$, then
\[
 b_{k-1}-b_k=1,\qquad
 b_{k+1}-b_k=\floor{(n-2a)/3}-1>0.
\]
\end{thm}

\begin{table}[h!]
\centering
\begin{tabular}{@{}lccrrr@{}}
\toprule
$\Phi$ & $\lambda$ & $\ell(t_\lambda)$ & $|I_\lambda|$ & $k$ &
$(b_{k-1},b_k,b_{k+1})$\\
\midrule
$\A_4$ & $(3,3,0,0,-6)$ & 42 & $2\,696$ & 29 & $(147,146,147)$\\
$\C_6$ & $(2,2,0^4)$ & 44 & $1\,145$ & 26 & $(61,60,61)$\\
$\B_8$ & $(2,2,0^6)$ & 56 & $2\,705$ & 32 & $(117,116,117)$\\
$\D_{10}$ & $(2,2,0^8)$ & 68 & $6\,621$ & 38 & $(245,244,245)$\\
\bottomrule
\end{tabular}
\caption{The first examples in the four families.}\label{tab:small}
\end{table}

All four examples in Table~\ref{tab:small} arise from the same equality
of adjacent Gaussian coefficients. Section~\ref{sec:signed} shows how
this equality survives the corrections for signed permutations until
we impose a bound on the largest part of a partition.

\newpage
\section{Counting ranks}\label{sec:count}
Write $\rho$ for the half-sum of the positive roots,
$\htg(\mu)=\langle2\rho,\mu\rangle$ and $C_+$ for the closed dominant
chamber. For a standard parabolic subgroup $U$ of $W_f$ put $U(q)=\sum_{w\in U}q^{\ell(w)}$.
The dominant lattice formula of Burrull, Gui and Hu \cite[\S4.2]{BGH} reads
\begin{equation}\label{eq:lattice}
 P_\lambda(q)=\sum_{\mu\in Q^\vee\cap C_+\cap\conv(W_f\lambda)}
     q^{\htg(\mu)} R_\mu(q^{-1}),\qquad
 R_\mu(q)=\frac{W_f(q)}{V_\mu(q)},\quad V_\mu=\Stab_{W_f}(\mu).
\end{equation}
In particular $\ell(t_\lambda)=\htg(\lambda)$. We use the usual finite
Weyl group products \cite[Ch.~7]{BB} and the notation
\[
 [r]=1+q+\cdots+q^{r-1},\qquad [r]!=\prod_{i=1}^r[i],\qquad
 \gauss{r}{j}=\frac{[r]!}{[j]![r-j]!}.
\]
Here $[0]!=1$ and $\coeff{u}$ denotes coefficient extraction, with
negative indices giving zero in power series.

\subsection{A direct counterexample in type \texorpdfstring{$\C_6$}{C6}}
For $\lambda=(2,2,0^4)$ the orbit polytope has inequalities
$\sum_i|x_i|\le4$ and $|x_i|\le2$ (see Section~\ref{sec:signed}).
The dominant lattice points are the nine partitions of size at most
four with parts at most two, padded with zeros. Since
$\htg(\mu)=\sum_{j=1}^6(14-2j)\mu_j$, the four partitions of size at most
two have height at most $24$.

For $r$ positive entries put $U_r=\prod_{j=0}^{r-1}[12-2j]$.
The signed permutations of the zero entries cancel from the quotient
in \eqref{eq:lattice}, leaving $U_r$ divided by the $q$-factorials of the
multiplicities of the positive parts. The last three columns of
Table~\ref{tab:five} give $\coeff{\htg(\mu)-i}R_\mu(q)$.

\begin{table}[h!]
\centering
\begin{tabular}{@{}lccrrr@{}}
\toprule
$\mu$ & $\htg(\mu)$ & $R_\mu(q)$ & $i=25$ & $i=26$ & $i=27$\\
\midrule
$(1,1,1)$ & 30 & $U_3/[3]!$ & 5 & 4 & 3\\
$(2,1)$ & 34 & $U_2$ & 10 & 9 & 8\\
$(1,1,1,1)$ & 36 & $U_4/[4]!$ & 17 & 15 & 14\\
$(2,1,1)$ & 42 & $U_3/[2]$ & 28 & 31 & 34\\
$(2,2)$ & 44 & $U_2/[2]$ & 1 & 1 & 2\\
\midrule
\multicolumn{3}{@{}l}{Rank numbers} & \textbf{61} & \textbf{60} & \textbf{61}\\
\bottomrule
\end{tabular}
\caption{The five contributing lattice points in type $\C_6$. Zeros are omitted.}
\label{tab:five}
\end{table}
For example, $U_2/[2]=[12](1+q^2+\cdots+q^8)$ has coefficients $1,1,2$
in degrees $19,18,17$. The column sums give a strict local minimum at
rank $26$. This computation alone disproves the conjecture.

\subsection{A partition sum}
For a partition $y$ padded to $r$ entries, let $m_j(y)$ count parts equal
to $j$, including zeros. Set
\[
 \nu(y)=\sum_{i=1}^r(i-1)y_i,\qquad
 M_r(y)=\frac{[r]!}{\prod_{j\ge0}[m_j(y)]!}.
\]
We write $\ell(y)$ for the number of positive parts. The following identity
will let us sum over a block of entries once the sum of that block is fixed.

\newpage
\begin{lem}\label{lem:part}
For $N\ge0$ and $r\ge1$,
\begin{equation}\label{eq:partition}
 \sum_{\substack{y\vdash N\\\ell(y)\le r}}
 q^{2\nu(y)}M_r(y)=\gauss{N+r-1}{r-1}.
\end{equation}
\end{lem}
\begin{proof}
The case $N=0$ is immediate. For $N>0$, group the partitions by their
number $k$ of positive parts. Subtract one from each such part to obtain a
partition $y'$ of $N-k$ padded to $k$ entries. Then
$2\nu(y)=2\nu(y')+k(k-1)$ and $M_r(y)=\gauss{r}{k}M_k(y')$.
By induction the sum equals
\[
 \sum_{k=1}^{\min(r,N)}
 q^{k(k-1)}\gauss{r}{k}\gauss{N-1}{k-1}.
\]
This counts partitions in a rectangle with $N$ rows and $r-1$ columns.
Choose the largest $k$ such that row $k$ has at least $k-1$ boxes,
counting empty rows. The $k$ by $(k-1)$ rectangle at the top left leaves
independent diagrams to its right and below it, in rectangles of sizes
$k$ by $(r-k)$ and $(N-k)$ by $(k-1)$, respectively.
\end{proof}

\section{Differences near the center of a Gaussian binomial}\label{sec:central}
For $N\ge0$ put
\[
 G_N(q)=\gauss{N+4}{4},\qquad
 c_j(N)=\coeff{2N+j}G_N(q)=c_{-j}(N).
\]
The symmetry follows by complementing diagrams in a $4$ by $N$ rectangle.
We suppress $N$ when it is fixed. The following formulas also follow
from the bivariate generating function $F_4$ of Stanley and Zanello
\cite[Example~2.3]{SZ}. We give a direct proof.

\begin{lem}\label{lem:central}
For $r\ge0$, with empty sums equal to zero,
\[
 c_{2r}-c_{2r+1}=\sum_{u=r}^{2r}h(N-u),\qquad
 c_{2r+1}-c_{2r+2}=\sum_{u=r+2}^{2r+1}h(N-u).
\]
In particular, $c_0-c_1=h(N)$, $c_1=c_2$ and $c_2-c_3=\ceil{N/3}$.
\end{lem}
\begin{proof}
Write $A(v)=\coeff{v}((1-q^2)(1-q^3)(1-q^4))^{-1}$. For $j\ge0$,
expand $(1-q)G_N$ through degree $2N-j$. No product of two of the
terms $q^{N+i}$ in the numerator can contribute. By symmetry,
\[
 c_j-c_{j+1}=A(2N-j)-\sum_{i=1}^4 A(N-j-i).
\]
Put $D(z)=(1-z)(1-z^2)(1-z^3)$. For $a,b,c\in\N$ with $2a+3b+4c=2N-j$,
$b$ is even for $j=2r$ and odd for $j=2r+1$. Hence
\[
 \sum_{N\ge0}A(2N-j)z^N=\frac{1}{D(z)}
 \begin{cases}z^r&j=2r,\\ z^{r+2}&j=2r+1,\end{cases}
 \quad
 \sum_{N\ge0}\sum_{i=1}^4A(N-j-i)z^N=\frac{z^{j+1}}{D(z)}.
\]
Subtract and cancel $1-z$. The coefficient of $z^v$ in
$1/((1-z^2)(1-z^3))$ is $h(v)$, which proves both sums.
Finally $h(N-1)+h(N-2)=\ceil{N/3}$ by \eqref{eq:h}.
\end{proof}

\newpage
\section{A fixed ray in type \texorpdfstring{$\A_4$}{A4}}\label{sec:ray}
We first treat $t=0$. Let $m\ge3$, $N=5m$ and
$\lambda=(m,m,0,0,-2m)$. For each dominant $\mu$ in \eqref{eq:lattice}
put $y_i=m-\mu_{6-i}$. This is a partition of $N$ padded to five entries.
By \cite[Proposition~4.1]{BGH}, the orbit polytope condition on $\mu$
is dominance order, which in type $\A$ compares partial sums. Indeed,
the simple coroots are $e_i-e_{i+1}$. Since
$\sum_{i=1}^r y_i=rm+\sum_{i=1}^{5-r}\mu_i$, the bounding partition
is $(3m,m,m,0,0)$. Thus $y$ runs over exactly the partitions satisfying
\begin{equation}\label{eq:cuts}
 y_1\le3m,\qquad y_1+y_2\le4m.
\end{equation}

As $2\rho=(4,2,0,-2,-4)$, we have $\htg(\mu)=4N-2\nu(y)$.
The stabilizer permutes equal entries, so $R_\mu=M_5(y)$. It follows that
\begin{equation}\label{eq:reversal}
 Q_{m,0}(q):=q^{4N}P_\lambda(q^{-1})
 =\sum_{\substack{y\vdash N,\ \ell(y)\le5\\y_1\le3m,\ y_1+y_2\le4m}}
   q^{2\nu(y)}M_5(y).
\end{equation}
Without the bounds \eqref{eq:cuts}, Lemma~\ref{lem:part} gives $G_N(q)$.
Rank $2N-j$ corresponds to degree $2N+j$ of $Q_{m,0}$.
We compute the terms removed by the two bounds in order.

\subsection{The largest part}
If $y_1>3m$, put $s=N-y_1\le2m-1$. Since $y_1>s$, the largest
part occurs once and the remaining four entries are unrestricted.
Their contribution, including the choice of position of the largest
part in the multinomial, is
\[
 q^{2s}[5]\gauss{s+3}{3},
 \qquad\deg=5s+4\le2N-1.
\]
Hence no such term reaches degree $2N$.

\subsection{The first two parts}
Suppose $y_1\le3m$ and $y_1+y_2>4m$. Put $s=y_3+y_4+y_5\le m-1$.
Then
\[
        2m-s\le y_2\le\floor{(N-s)/2},\qquad y_2>s .
\]
The first two entries are strictly separated from the last three, so
their interleavings give the factor $\gauss{5}{2}$. For $u=y_2$ the pair
has weight $q^{2u}[2]$ if $2u<N-s$, and $q^{2u}$ if $2u=N-s$. These
weights cover the powers from $4m-2s$ to $N-s$ exactly once. The tail
contributes $q^{4s}\gauss{s+2}{2}$ by Lemma~\ref{lem:part}. Thus at fixed
$s$ the excluded polynomial is
\begin{equation}\label{eq:second}
 q^{4m+2s}\gauss{5}{2}[m+s+1]\gauss{s+2}{2},
 \qquad\deg=5m+5s+6 .
\end{equation}

\subsection{The three ranks}
Only $s=m-1$ in \eqref{eq:second} reaches degree $2N$. Its top degree
is $2N+1$, and each of its three unshifted factors is monic with next
coefficient one. Thus the losses at degrees $2N+2,2N+1,2N$ are $0,1,3$.
By Lemma~\ref{lem:central},
\begin{equation}\label{eq:ray}
 (b_{2N-2},b_{2N-1},b_{2N})
   =(c_2,c_1-1,c_0-3)=(c_1,c_1-1,c_1+h(N)-3).
\end{equation}
For $m=3$, the triple $(147,147,150)$ becomes $(147,146,147)$.
For all $m\ge3$ we have $h(5m)\ge3$ by \eqref{eq:h}, proving the local
minimum on the fixed ray.

\newpage
\section{Moving into the dominant chamber}\label{sec:move}
Take $t\in\N$, $m\ge3(t+1)$ and $\lambda=(m,m-t,t,0,-2m)$.
Keep $N=5m$ and put $Q_{m,t}(q)=q^{4N}P_\lambda(q^{-1})$.
The bounding partition now equals $(3m,m,m-t,t,0)$. Comparing the
first three parts adds exactly one condition to \eqref{eq:cuts},
\[
                      y_4+y_5\ge t.
\]
Write $E_j=\coeff{2N+j}(Q_{m,0}-Q_{m,t})$ for the corresponding loss.
Recall $T=\binom{t+1}{2}$, $M=12T+3$, and put $J=5t+2$.

\begin{lem}\label{lem:loss}
For $j=0,1,2$ we have
\begin{equation}\label{eq:E}
 E_j=\sum_{s=0}^{t-1}\coeff{5s+6-j}
     \frac{\gauss{5}{2}[s+1]}{(1-q)(1-q^2)}.
\end{equation}
If $m\ge 6T+3$, this also holds for all $|j|\le J$.
\end{lem}
\begin{proof}
There is nothing to prove for $t=0$. Fix $s=y_4+y_5<t$.
First choose an arbitrary triple $x_1\ge x_2\ge x_3\ge0$ of sum $N-s$
and a pair $y_4\ge y_5\ge0$ of sum $s$. We temporarily ignore
\eqref{eq:cuts} and the order between blocks. Multiplying the two block
sums from Lemma~\ref{lem:part} by the interleaving factor gives
\begin{equation}\label{eq:blocks}
 q^{6s}\gauss{5}{2}\gauss{N-s+2}{2}[s+1],
 \qquad\deg=2N+5s+6.
\end{equation}
We check that the terms contributing to our degrees automatically
satisfy the old bounds and have $x_3>y_4$. This strict inequality is
needed for the multinomial to factor across the blocks.

Let $D=0$ for the first assertion and $D=J$ for the second. In either
sum, the power before the multinomial factors is
\[
 2x_2+4x_3+6y_4+8y_5=2N+4s+2y_5-2(x_1-x_3).
\]
The remaining factors have total degree at most $\binom52=10$. As
$2y_5\le s$, reaching degree $2N-D$ or higher requires
$2(x_1-x_3)\le5s+10+D$. Consequently
\[
 3x_3\ge5m-6s-10-D\ge3m,\qquad
 3x_1\le5m+4s+10+D\le9m.
\]
Indeed, $6s+10+D\le2m$ in both ranges. For $D=0$ the left side is at
most $6t+4$, and for $D=J$ it is at most $11t+6\le12T+6$.
Thus $x_3\ge m>s$, $x_1\le3m$ and
$x_1+x_2=N-s-x_3\le4m$. The product \eqref{eq:blocks} counts precisely
the required terms in these degrees.

The factors after $q^{6s}$ are reciprocal. Reading from their top degree
gives index $5s+6-j$. Since $5s+6+D<N-s+1$, neither numerator factor
of $\gauss{N-s+2}{2}$ affects this coefficient, giving \eqref{eq:E}.
\end{proof}

\subsection{Evaluating the loss}
Put $f(u)=\coeff{u}\bigl(\gauss{5}{2}/((1-q)(1-q^2))\bigr)$.
The coefficients of $\gauss{5}{2}$ are $1,1,2,2,2,1,1$.
The difference $f(u)-f(u-1)$ sums the entries at indices $u,u-2,\ldots$,
treating missing entries as zero. It lies between $0$ and $6$.
From $f(4)=13$ the successive increments alternate between $4$ and $6$,
so for $u\ge4$ we have
\begin{equation}\label{eq:f}
 f(u)=5u-7-\mathbf1_{\{u\text{ odd}\}}.
\end{equation}

\newpage
\subsection{The two differences}
Whenever \eqref{eq:E} holds at both $j$ and $j+1$, multiplication by
$1-q$ cancels the sum of consecutive powers in $[s+1]$, giving
\begin{equation}\label{eq:loss-diff}
 E_j-E_{j+1}
 =\sum_{s=0}^{t-1}\bigl(f(5s+6-j)-f(4s+5-j)\bigr).
\end{equation}
For $j=0,1$, both arguments are at least four. The summand equals
$5(s+1)+\mathbf1_{\{s\text{ even}\}}$ for $j=0$ and
$5(s+1)-\mathbf1_{\{s\text{ even}\}}$ for $j=1$. Thus
\[
 E_0-E_1=5T+\ceil{t/2},\qquad E_1-E_2=5T-\ceil{t/2}.
\]

\begin{proof}[Proof of Theorem~\ref{thm:A}]
Subtracting $E_2,E_1,E_0$ from the three entries of \eqref{eq:ray} gives
\[
 b_{k-1}-b_k=1+5T-\ceil{t/2},\qquad
 b_{k+1}-b_k=h(5m)-2-5T-\ceil{t/2}.
\]
This proves the formulas, since $h(5M)=h(60T+15)=10T+3$.
By \eqref{eq:h}, $h(5m)\le10T+2$ if $m<M$, while $h(5m)\ge10T+4$
if $m>M$. Indeed, in the latter case $5m-60T\ge20$ and
$h(u)\ge4$ for every $u\ge20$. This compares the neighbors of $k$.
Since $\delta_t>0$, rank $k$ cannot maximize and is a strict local
minimum for $m\ge M$.

Suppose now that $m\ge6T+3$. For $2\le j\le J$, neither exclusion in
Section~\ref{sec:ray} reaches degree $2N+j$. Hence $b_{2N-j}=c_j-E_j$.
Also $E_J=0$ since $5s+6<J$ for $s<t$. Put $H=\floor{(N-J)/6}$.
As $N\ge30T+15$ and $J=5t+2\le5T+2$, we have $H>4T$.

For $2\le i\le J$, every summand of $c_i-c_{i+1}$ in
Lemma~\ref{lem:central} is at least $H$. There are at least two summands
for even $i$ and at least one for odd $i$. Thus $c_J>c_{J+1}$.
For $3\le j\le J$, summing from $i=2$ through $j-1$ gives
\[
 c_2-c_j\ge\tfrac32(j-2)H>6T(j-2)\ge E_2-E_j.
\]
The last step uses \eqref{eq:loss-diff} and $f(u)-f(u-1)\le6$, which
give $E_i-E_{i+1}\le6\sum_{s=0}^{t-1}(s+1)=6T$.
Thus $b_{2N-j}<b_{2N-2}$ for $3\le j\le J$. For $|j|>J$,
coefficientwise comparison with $G_N$ gives
\[
 b_{2N-j}\le c_{|j|}\le c_{J+1}<c_J=b_{2N-J}\le b_{2N-2}.
\]

Finally, for $1\le r\le J$, the monotonicity of $f$ gives
$E_{-r}\ge E_0$ by \eqref{eq:E}. The term $s=m-1$ in \eqref{eq:second}
also removes at least one contribution at degree $2N-r$. Indeed, the
three factors after the power of $q$ have no internal zeros and their
total degree is $4m+3\ge r+1$. Therefore
\[
 b_{2N+r}<c_1-E_0\le c_0-3-E_0=b_{2N},
\]
since $c_0-c_1=h(N)\ge3$. This excludes the remaining ranks and,
for $m\ge M$, proves strict local maximality at both neighbors of $k$.
\end{proof}

\begin{table}[h!]
\centering
\begin{tabular}{@{}rrrcrr@{}}
\toprule
$t$ & $m$ & $|I_\lambda|$ & Maximizing ranks & Maximum & Deficit\\
\midrule
0 & 3 & $2\,696$ & $28,30$ & $147$ & 1\\
1 & 15 & $1\,112\,741$ & $148,150$ & $12\,909$ & 5\\
2 & 39 & $47\,672\,491$ & $388,390$ & $213\,889$ & 15\\
3 & 75 & $639\,508\,876$ & $748,750$ & $1\,494\,041$ & 29\\
\bottomrule
\end{tabular}
\caption{Theorem~\ref{thm:A} at $m=M$. The deficit is $b_{10m}-b_{10m-1}$.}\label{tab:peaks}
\end{table}

\newpage
\section{The families in types \texorpdfstring{$\C_n,\B_n,\D_n$}{C, B and D}}
\label{sec:signed}
We now prove Theorem~\ref{thm:BCD}. Keep its notation and put $L=2n-a$.
Then $2\rho=(L,L-2,\ldots,L-2n+2)$ and $\ell(t_\lambda)=4L-4$.
The orbit of $\lambda=(2,2,0^{n-2})$ consists of all its signed permutations,
also in type $\D$ since the sign of a zero entry can be changed freely.
Its convex hull is
\[
                 \sum_i|x_i|\le4,\qquad |x_i|\le2 .
\]
Indeed, in each orthant the vertices of this region have at most two
nonzero coordinates, all of absolute value two. Those with fewer than
two are averages of orbit points.

The dominant lattice points are partitions $\mu$ of size $s\le4$ with
$\mu_1\le2$, subject to $s$ even in types $\B,\D$ by the coroot lattice
condition. In type $\D$ the last coordinate must be zero, since otherwise
dominance forces every coordinate to have absolute value at least one.

\subsection{Removing the largest-part bound}
Set $Q=q^{4L}P_\lambda(q^{-1})$ and let $\wt Q$ be the sum obtained by
temporarily allowing all largest parts. A partition of size $s$ contributes
$q^{L(4-s)+2\nu(\mu)}R_\mu(q)$. We need the coefficients at
\[
             d_j=2L-j,\qquad j=1,2,3,
\]
corresponding to ranks $2L+j$. Thus sizes $s\le2$ do not contribute
and we work modulo $q^{2L}$.

Suppose $\mu$ has $r$ positive parts. The stabilizer on the zero
coordinates is a Weyl group of the same type and rank $n-r$, while the
equal positive parts give symmetric groups. The finite Weyl group
products yield
\[
 R_\mu(q)=
 \frac{\prod_{i=0}^{r-1}[2n-2i]}{\prod_{u>0}[m_u(\mu)]!}
 \begin{cases}
 1 &\text{in types $\B,\C$},\\[2pt]
 \dfrac{1+q^{n-r}}{1+q^n}&\text{in type $\D$}.
 \end{cases}
\]
The correction follows from $W(\B_n)(q)=(1+q^n)W(\D_n)(q)$.

\subsection{Summing by the number of positive parts}
Write $D_s=\prod_{i=1}^s(1-q^i)$, $z=q^n$ and $x=z^2$.
Subtracting one from each positive part as in Lemma~\ref{lem:part}
shows that $\sum_\mu q^{2\nu(\mu)}M_r(\mu)$ over the positive $r$-tuples
in weakly decreasing order with sum $s$ equals
$q^{r(r-1)}\gauss{s-1}{r-1}$. Now
\[
 q^{r(r-1)}\frac{\prod_{i=0}^{r-1}[2n-2i]}{[r]!}
   =\frac{\prod_{i=0}^{r-1}(q^{2i}-x)}{D_r}.
\]
Accordingly, define the polynomial in $v,x$ with coefficients in $\Z[q]$
\[
 A_s(v,x)=\sum_{r=1}^s v^r\gauss{s-1}{r-1}\frac{D_s}{D_r}
                            \prod_{i=0}^{r-1}(q^{2i}-x).
\]
Only type $\C$ allows $s=3$, where the extra power of $q$ is $x$.
The factor $q^{-r}$ in the type $\D$ correction amounts to taking $v=q^{-1}$.
We obtain
\begin{equation}\label{eq:types}
 D_4\wt Q\equiv
 \begin{cases}
  A_4(1,x)+x(1-q^4)A_3(1,x)&\text{in type $\C$},\\
  A_4(1,x)&\text{in type $\B$},\\
  \bigl(A_4(1,x)+zA_4(q^{-1},x)\bigr)/(1+z)&\text{in type $\D$}
 \end{cases}
 \pmod{q^{2L}}.
\end{equation}

\newpage
\subsection{Comparison with \texorpdfstring{$G_L$}{the Gaussian binomial}}
Put
\[
 U_a=\sum_{i=1}^4q^{i-a},\qquad R=(1+q^2)(1-q^3),\qquad
 B=q^{-1}(1-q^4),\qquad H=q^{-2}(1+q-q^2)[3](1-q^4).
\]
Treat $x$ as an indeterminate for the moment. Only the constant and
linear coefficients of $A_4$ will be needed. In the product defining
$A_s$ these coefficients are $q^{r(r-1)}$ and
$-q^{(r-1)(r-2)}\sum_{i=0}^{r-1}q^{2i}$. More explicitly, with
$C_r=\gauss{3}{r-1}D_4/D_r$, this gives
\[
\begin{aligned}
 [x^0]A_4(v,x)&=vC_1+q^2v^2C_2+q^6v^3C_3+q^{12}v^4,\\
 -[x]A_4(v,x)&=vC_1+(1+q^2)v^2C_2+q^2(1+q^2+q^4)v^3C_3\\
 &\hspace{2em}{}+q^6(1+q^2+q^4+q^6)v^4 .
\end{aligned}
\]
Substituting $v=1,q^{-1}$ and collecting powers of $q$ yields
\[
 \begin{array}{c|cc}
        & [x^0]A_4(v,x) & -[x]A_4(v,x)\\ \hline
 v=1    &1   &U_1+R\\
 v=q^{-1}&1+B &U_2+R+H
 \end{array}
 \qquad A_3(1,0)=1 .
\]
Also $D_4G_L=\prod_{i=1}^4(1-xq^{i-a})$ when $x=q^{2n}$, with first
two terms $1-xU_a$. Using $U_1-U_0=1-q^4$ and $U_2-U_1=B$ in
\eqref{eq:types} now gives
\begin{equation}\label{eq:comparison}
 D_4(\wt Q-G_L)\equiv -xR+\mathbf1_{\{a=2\}}(zB-z^3H)
                 \pmod{q^{2L}}.
\end{equation}
Indeed, the extra term for type $\D$ before truncation is
\[
 xB+\frac{z}{1+z}\bigl(B-x(B+H)\bigr)
            =zB-\frac{z^3H}{1+z}.
\]
All omitted terms have degree at least $2L$ after substitution.
In types $\B,\C$, terms divisible by $x^2$ start at $4n$ or higher.
In type $\D$, the coefficients of $A_4(q^{-1},x)$ have no powers
below $q^{-4}$. Hence omitted terms start no lower than $4n-4=2L$,
also when expanding $(1+z)^{-1}$ in the last display.

Dividing \eqref{eq:comparison} by $D_4$ gives
\begin{equation}\label{eq:mainBC}
 \wt Q\equiv G_L-\frac{x}{(1-q)(1-q^2)^2}
                +\mathbf1_{\{a=2\}}K\pmod{q^{2L}},
\end{equation}
where
\[
 K=\frac{q^{n-1}}{D_3}
    -\frac{q^{3n-2}(1+q-q^2)}{(1-q)^2(1-q^2)} .
\]

\subsection{Two differences}
For $j=1,2$ write
$\Delta_j F=\coeff{d_j}(1-q)F$. Thus $\Delta_j Q=b_{2L+j}-b_{2L+j+1}$.
When $a=2$, extraction from $K$ gives
\[
 \Delta_j K=h(3n-3-j)-
                   \left(1+\ceil{(n-2-j)/2}\right)=0.
\]
Indeed, the coefficient of degree $u\ge0$ in
$(1+q-q^2)/((1-q)(1-q^2))$ is $1+\ceil{u/2}$. By \eqref{eq:h}
the two values of $h$ above are $\lfloor n/2\rfloor$ and
$\lfloor(n-1)/2\rfloor$, respectively.

\newpage
Put $p=n-a$. Since $d_j-2n=2p-j$, the coefficients of $x/(1-q^2)^2$
at $d_1,d_2$ are $0,p$. By Lemma~\ref{lem:central} with $N=L$,
\eqref{eq:mainBC} therefore gives
\begin{equation}\label{eq:delta}
             \Delta_1\wt Q=0,\qquad
             \Delta_2\wt Q=\ceil{L/3}-p .
\end{equation}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:BCD}]
We restore the condition $\mu_1\le2$. Among partitions of sizes three
and four this removes $(4)$, $(3,1)$ and, only in type $\C$, $(3)$.
The contribution of $(4)$ has degree at most $2n-1<d_3$.
The partition $(3)$ in type $\C$ gives $x[2n]$, with coefficients
$(1,1,1)$ at $d_1,d_2,d_3$. Neither affects the two differences.

The term of $(3,1)$ is
\[
 q^2[2n][2n-2]\begin{cases}
 1 &\text{in types $\B,\C$},\\
 (1+q^{n-2})/(1+q^n)&\text{in type $\D$}.
 \end{cases}
\]
Its degree is $4n-2$ in types $\B,\C$ and $4n-4$ in type $\D$.
After removing $q^2$, the polynomial is reciprocal with initial
coefficients $1,2,3,4$. In type $\D$ this also follows by replacing
$[2n]/(1+q^n)$ by $[n]$. Reading from the top gives
\[
 \begin{array}{c|ccc}
            & d_1 & d_2 & d_3\\ \hline
 \C_n       & 0&1&2\\
 \B_n,\D_n  & 2&3&4
 \end{array}
\]
for its three contributions. Thus removing $(3,1)$ adds one to each
difference in \eqref{eq:delta}. With $k=2L+2$ we conclude that
\[
 b_{k-1}-b_k=1,\qquad
 b_{k+1}-b_k=p-\ceil{L/3}-1=\floor{(n-2a)/3}-1 .
\]
The last expression is positive for $n\ge6+2a$.
\end{proof}

\section{Computational verification}\label{sec:checks}
The proofs require no computer calculations. The accompanying program
\texttt{verify.py} uses \eqref{eq:lattice} to reproduce all three tables.
For Table~\ref{tab:small} it also computes a reduced word for $t_\lambda$
by reflecting the translated fundamental alcove back to the base alcove,
decreasing the length by one at each step.

Starting with $\{e\}$, the program scans this word from left to right.
At each letter $s$, it keeps the current elements $w$ and adds all
products $ws\in\W$, discarding duplicates. By the subword property
\cite[Theorem~2.2.2]{BB}, the resulting set lies in $I_\lambda$. Conversely,
each $w\in I_\lambda$ admits a reduced expression inside the given word.
Every prefix belongs to $\W$, since a finite simple left descent of a
prefix would also be a left descent of $w$. Thus the procedure finds
all of $I_\lambda$.

The two methods agree at every rank in all four examples, a total of
$214$ comparisons. The file \texttt{checks.log} records the reduced words,
rank numbers and further tests of the formulas.

\end{document}